\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hmargin=1.08in,vmargin=1.0in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Hybrid Clause Exchange on Regular Exact Cover},
  pdfauthor={Uladzislau Artsemyeu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\CG}{\operatorname{CG}}
\newcommand{\X}{\{0,1\}^I}
\newcommand{\bad}{\mathcal B}
\newcommand{\terms}{\mathcal M}
\newcommand{\holds}{\models}
\setlist{itemsep=2pt,topsep=3pt}
\begin{document}
\begin{center}
{\LARGE\bfseries Hybrid Clause Exchange on Regular Exact Cover\par}
\vspace{12pt}
{\large Uladzislau Artsemyeu}\\[3pt]
{\small Independent researcher}
\end{center}

\begin{abstract}
A prover may query input bits and publish clauses of arbitrary width.
Each publication requires a polynomial calculus refutation under the
falsifying assignment, with a fresh choice of field. We prove that
arbitrarily large unsatisfiable regular exact-cover instances on $N$
distinct triples have empty second Chv\'atal--Gomory closure but require
hybrid proofs of cost $\exp(\Omega(N/\log^2 N))$. More generally,
survival at exclusion width $4r$ implies a cost of at least
$\exp(r^2/(2N))$. For a fixed finite collection of finite fields the
asymptotic lower bound follows from Li's width theorem and the earlier
coupled-flow construction. We give a direct proof uniform over all fields.
A single restriction shortens query paths, messages and certificate
monomials simultaneously. We then replay each certificate under a small
set of pins, so the argument needs no conversion of a tree into a list of
publications. The direct bound and its application are formalized in Lean.
\end{abstract}

\section{Introduction}

Algebraic provers over different fields can exchange Boolean clauses.
If one prover rules out a partial assignment, another can use the
exclusion without translating the proof. How much does this cost when
both the clause widths and the degrees of the proofs are unrestricted?

Consider an exact-cover instance $H$ with $N$ distinct triples in which
each element occurs three times. Its columns are the triples. A solution
selects columns so that every element is covered exactly once. Write
$P(H)$ for the incidence relaxation with unit box constraints.
Our earlier coupled-flow construction~\cite{Flow} separates two rounds of
semantic rounding from repeated exchange of \emph{bounded-width}
exclusions. The following result allows wide clauses and adaptive queries.

\begin{theorem}[Size separation]\label{thm:main}
For arbitrarily large $N$ there is such an $H$ with
$\CG^2(P(H))=\varnothing$ for which hybrid exchange refutations exist
and every one of them has cost at least
\[
  \exp\!\left(\frac{N}
  {2\bigl(10^9(\lfloor\log_2 N\rfloor+2)\bigr)^2}\right).
\]
Here each query costs one. A publication costs two plus the total number
of expanded monomials in its certificate, including used premise lines.
The final contradiction at a leaf is a publication.
\end{theorem}

The lower bound concerns a proof system. The upper bound counts
rounds of a semantic closure on real points. It gives no estimate on
the length of a syntactic cutting-planes derivation.

\paragraph{Relation to prior work.}
Impagliazzo, Pudl\'ak and Sgall~\cite{IPS} relate polynomial calculus
size to degree in a single field. Li~\cite[Theorem~1.1]{Li} proves a
width--cost theorem for several fields and several forms of clause
exchange. For a fixed nonempty finite set of finite fields, the
asymptotic bound in Theorem~\ref{thm:main} is a consequence of Li's
theorem and~\cite[Theorem~1.1]{Flow}. Section~\ref{sec:li} gives the
comparison explicitly. The direct argument below adapts Li's
simultaneous pruning to the binary setting. It includes the path to
each query in the count and handles each branch in place. The same
numerical bound works if the prover may choose any field, finite or
infinite, separately at every publication.

\section{Two proof models}\label{sec:models}

Let $I$ be the set of columns, $|I|=N>0$, and let $R_j\subseteq I$ be
the columns containing element $j$. We ignore unused labels. Thus
$|R_j|=3$. The row equation is $\sum_{i\in R_j} x_i=1$ over the
integers. The incidence relaxation imposes the same equations on
$[0,1]^I$. For a set $P$ of real points, $\CG(P)$ retains its points
satisfying $a\cdot x\le\lfloor b\rfloor$ for every inequality
$a\cdot x\le b$ valid on $P$ with $a$ integral and $b$ rational.
All logarithms in estimates are natural unless a base is indicated.

\subsection{Local exclusion sharing}

A pattern $a$ prescribes bits on a set $\dom a\subseteq I$. Its width
is $|\dom a|$. Fix a positive integer $d$, and let $\bad$ be a set of
excluded patterns of width at most $d$. A probe $a$ also has width at
most $d$. A vector $x\in\X$ is \emph{allowed on $U$} under $(\bad,a)$
if it extends $a$, satisfies every row contained in $U$, and avoids
every pattern of $\bad$ whose domain is contained in $U$. The pins of
$a$ apply even outside $U$.

A polynomial is an admissible input for this probe if, on the Boolean
cube, it depends only on some $U$ of size at most $2d$ and vanishes on
all vectors allowed on $U$. Different inputs may have different scopes.
A polynomial calculus (PC) certificate uses one field. It starts from
admissible inputs and may take scalar linear combinations or multiply
by one variable. A derivation of $1$ rejects the probe if every line,
including every input used, has formal total degree at most $2d$.
Boolean identities are permitted since they vanish on the entire cube.

We say that $H$ \emph{survives at width $d$} if, starting with no
exclusions, no finite sequence of such rejections can reject the empty
probe. Once rejected, a pattern may be added to the exclusions.
The earlier theorem~\cite[Definition~2.1 and Theorem~1.1]{Flow} also
allows positive and signed moment tests. We only need its PC consequence.
The Lean hypothesis includes the moment tests.

\subsection{Hybrid clause exchange}

Use a signed literal $(i,v)$ to mean $x_i=v$. A finite set $T$ of
literals denotes their conjunction, written $x\holds T$. The empty set
is always true. Publishing $T$ means excluding it, or equivalently
announcing the clause $\bigvee_{(i,v)\in T}(x_i\ne v)$. Inconsistent
conjunctions are allowed. The state consists of the query path $P$,
written as a conjunction, and the set $\Gamma$ of published conjunctions
available on that path. Both start empty.

For example, publishing $\{(i,0),(j,1)\}$ asserts the clause
$x_i\lor\neg x_j$. To justify it one temporarily assumes $x_i=0$
and $x_j=1$. A later prover can use the resulting clause without
repeating this argument.

A certificate over a field $K$ uses two formal variables $X_{i,0},X_{i,1}$
per input bit. At a Boolean vector $x$ their values are the indicators
$[x_i=0],[x_i=1]$. A line denotes a polynomial set equal to zero.
Within a certificate we use the PC rules above on these formal variables,
without a degree bound. Earlier lines can be reused.

\begin{definition}[Publication]\label{def:exchange}
To publish $C$, derive $1$ in a single field from any finite list of
the following inputs.
\begin{enumerate}[label=(\roman*)]
\item Any polynomial vanishing at every Boolean vector under the twin
interpretation.
\item A polynomial with at most one nonzero monomial that vanishes
whenever $x\holds P$ and $x\holds C$. It may instead require, in
addition to those pins, either one specified row to hold or one specified
$T\in\Gamma$ to be avoided.
\end{enumerate}
The new state is $(P,\Gamma\cup\{C\})$. The cost is
$2+\sum_L |\operatorname{supp} L|$, summing over the certificate lines
with multiplicity. Support counts distinct monomials with nonzero
coefficients after collecting terms in the formal polynomial ring.
\end{definition}

Alternatively the prover may pay one to query $i$, creating both
children with $(i,0)$ and $(i,1)$ respectively added to $P$. They
inherit $\Gamma$ separately. A branch may stop for free when
$\varnothing\in\Gamma$. Total cost sums over the tree. A flat proof
makes no queries.

\begin{proposition}\label{prop:complete}
An exchange refutation exists exactly when $H$ has no exact cover.
\end{proposition}
\begin{proof}
A cover chooses a branch at every query. If it avoids earlier messages
but satisfies $C$, every premise in its certificate vanishes at the
cover. Both PC rules preserve this property, contradicting the line $1$.
Hence the cover avoids all messages and the branch cannot stop.
Conversely, query every bit. At each leaf some row fails. Under that
path the violated row permits the constant $1$ as an input of type (ii),
so the empty conjunction can be published.
\end{proof}

\paragraph{Comparison of costs.}
Encode each row by one positive ternary clause and three negative
binary clauses. A false-clause monomial of a restricted input vanishes
under the path and its original row. A restricted earlier clause uses
its ancestor message in place of the row. The temporary falsifying
units use only the pins, and the Boolean and complement axioms have
type (i). Thus the flat and hybrid proofs in~\cite[Definition~2.1]{Li}
give proofs here. Each source publication already pays a message charge
and at least one line charge in addition to its monomials. Each native
terminal refutation pays a leaf node and at least one line charge.
These cover the two units in Definition~\ref{def:exchange}. A source
query pays for its node. Consequently our cost is at most the source
cost on the translated proof.

\section{A direct transfer from survival}\label{sec:transfer}

\begin{theorem}\label{thm:transfer}
Suppose $H$ survives at width $d$ and $1\le r$ with $4r\le d$.
Every hybrid exchange refutation of cost $s$ satisfies
\[
                   s\ \ge\ \exp\bigl(r^2/(2N)\bigr).
\]
\end{theorem}

A single small restriction will serve for all fields and all branches.
The restriction need not satisfy the instance. Its role is to leave
enough compatible extensions for each local calculation.

\subsection{Surviving patterns and a common projection}

Starting from the empty set of exclusions, repeatedly add all rejected
patterns. There are finitely many patterns, so the process stabilizes
at a set $\bad$. Simultaneous additions can be serialized because
adding exclusions preserves all earlier rejections. Call a pattern
\emph{safe} if it is outside $\bad$. The empty pattern is safe by
survival.

\begin{lemma}\label{lem:safe}
If $a$ is safe, every scope $U$ of size at most $2d$ admits a vector
allowed under $(\bad,a)$. Every restriction of a safe pattern is safe.
If $U$ contains $\dom a$ and $|U|\le d$, an allowed vector on $U$
restricts there to a safe extension of $a$.
\end{lemma}
\begin{proof}
Otherwise the constant $1$ would be an admissible input on a scope
without an allowed vector, rejecting $a$. To check a restriction, take
an allowed vector on its domain. It agrees with the restriction and
must avoid every excluded pattern there. The same reasoning applies
to the restriction of any allowed vector to $U$.
\end{proof}

For $|\dom a|<d$, a literal $(i,v)$ is \emph{possible} at $a$ if
some vector allowed on $\dom a\cup\{i\}$ has $x_i=v$. At least one
value is possible. Call $i$ free if both are possible. Possibility
can only decrease under extension of $a$. Let $\pi_a$ keep free bits
and replace all other bits by their unique possible values. If $x$
is allowed under an extension of $a$ on a scope $U$ containing
$\dom a$, then $\pi_a(x)$ agrees with $x$ on $U$. Indeed the same
vector witnesses possibility on each smaller one-bit extension.

For a conjunction $T$, let $V_a(T)$ consist of its free coordinates.
Call $T$ heavy if all its literals are possible and it contains at
least $r$ signed literals on free coordinates. Otherwise call it light.
If a light $T$ is ever true after $\pi_a$, then $|V_a(T)|<r$. In
particular, the projected truth indicator of a light conjunction is
either identically zero or depends on fewer than $r$ bits.

\begin{lemma}[Simultaneous pruning]\label{lem:prune}
Let $r\le N$ and let $\terms$ contain $M$ conjunctions.
If $M<\exp(r^2/(2N))$, some safe pattern of width at most $r$
makes every member of $\terms$ light.
\end{lemma}
\begin{proof}
Begin with the empty pattern. When $B>0$ conjunctions are heavy, there
are at least $rB$ incidences with free signed literals. Some signed
literal occurs in at least $rB/(2N)$ heavy conjunctions. Pin its
opposite, which is possible. Lemma~\ref{lem:safe} supplies a safe
extension by that bit. Every conjunction containing the chosen literal
ceases to be heavy. No light conjunction becomes heavy. Each step
therefore reduces the heavy count by a factor at most $1-r/(2N)$.
After at most $r$ steps the remaining count is at most
$M(1-r/(2N))^r\le M\exp(-r^2/(2N))<1$.
\end{proof}

\subsection{Which conjunctions to prune}

For a monomial in the formal twins take the set of its variables,
forgetting exponents. Under Boolean evaluation it gives the indicator
of that conjunction, up to its coefficient. Include the following
conjunctions in $\terms$:
\begin{itemize}
\item the path at every query,
\item the path and the message at every publication,
\item the variable set of every monomial of every certificate line.
\end{itemize}
Repeated sets may be discarded, so $|\terms|\le s$. In particular,
a long path is charged once at its node, regardless of its length.

Suppose for contradiction that $s<\exp(r^2/(2N))$. In the presence of
a refutation we have $N>2d$, since otherwise Lemma~\ref{lem:safe}
on the whole scope at the empty pattern would give a cover, contrary to
Proposition~\ref{prop:complete}. Apply Lemma~\ref{lem:prune} and fix $a$
throughout the proof. Write $\pi=\pi_a$ and $V(T)=V_a(T)$.
All conjunctions in $\terms$ are light. For every polynomial line $L$,
write $\widehat L$ for its Boolean evaluation after $\pi$. Each surviving
term depends on fewer than $r$ coordinates. Hence the multilinear
degree of $\widehat L$ is at most $r$ over the field of that line.
The line as a whole may depend on many more than $r$ coordinates.

A safe extension $b$ of $a$ \emph{sees} $T$ if
$V(T)\subseteq\dom b$ and $\pi(x)\holds T$ for some completion $x$
of $b$. Every completion then works. Seeing persists under extension.
A state $(P,\Gamma)$ respects the exclusions if
\begin{equation}\label{eq:inv}
\text{no safe extension of $a$ sees both $P$ and any $T\in\Gamma$.}
\end{equation}
The empty state satisfies this condition. We will maintain it along a
branch on which a safe extension sees the path.

Two features of this invariant matter. The witness to the path can
change as the branch grows. We can therefore forget old query values
whenever the projection has made them constant. Also, we require
compatibility with each published clause separately. A clause cannot
be falsified by any safe extension seeing the path, even if its own
free coordinates were absent from the witness when it was published.

\subsection{Replaying a publication}

\begin{lemma}\label{lem:pub}
If a state respects the exclusions, it still does so after a publication
in the pruned tree.
\end{lemma}
\begin{proof}
Suppose some safe extension sees $P$ and the new message $C$. Restrict
it to $\dom a\cup V(P)\cup V(C)$, obtaining a safe pattern $b$
of width at most $3r$ still seeing both. We will reject $b$ in the
field of this certificate, contradicting saturation.

\emph{Earlier messages.}
For each $T\in\Gamma$ there is a scope of size at most $4r$ on which
every vector allowed under $(\bad,b)$ avoids $T$ after projection.
This is immediate if $T$ is impossible after projection. Otherwise take
\[
                         U_T=\dom b\cup V(T).
\]
Since $T$ is light, $|U_T|\le 4r\le d$. If an allowed vector on $U_T$
realized $T$ after projection, its restriction to $U_T$ would be a
safe extension seeing both $P$ and $T$, contrary to~\eqref{eq:inv}.
No joint extension satisfying all earlier messages is needed.

\emph{Premises.}
Take a used premise $f$. An identity of type (i) projects to zero.
Otherwise $\widehat f$ depends on at most $r$ bits because $f$ has at
most one monomial. It vanishes on an allowed scope for the following
reasons. All completions of $b$ realize the path and temporary pins
after projection. For a premise requiring a row $R_j$, use
$\dom a\cup R_j$, of size at most $r+3\le 4r$.
On this scope projection preserves the values of an allowed vector,
including the row. For a premise requiring avoidance of an earlier
message, use the scope just established. Enlarge the chosen scope by
the at most $r$ bits of dependence of $\widehat f$. Allowedness
on the larger scope implies allowedness on the smaller one. The total
scope size is at most $5r\le 2d$. Thus the multilinear representative
of $\widehat f$ is an admissible input for the probe $b$.

\emph{Lines.}
Use multilinear representatives throughout the replay. On the Boolean
cube each function on $t$ bits has a unique such polynomial of degree
at most $t$, over every field. This follows by successively writing
a function as $A+x_iB$ in its last coordinate. Linear combinations
of multilinear representatives stay multilinear. Multiplication by a
twin becomes multiplication by $0,1,x_i$ or $1-x_i$ after projection.
In the last two cases the unreduced product has degree at most $r+1$.
For example, the difference between $x_i(A+x_iB)$ and its reduction
$x_i(A+B)$ is $(x_i^2-x_i)B$. It vanishes on the whole cube, so it
is itself an admissible identity of degree at most $r+1$. The correction
for $1-x_i$ has the opposite sign. Each resulting line again has
degree at most $r$ by the simultaneous pruning of its own terms.
The final line yields $1$ within the budget $2d$.
\end{proof}

\subsection{Following a branch}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
At the root, $a$ sees the empty path. A publication keeps the path and
preserves~\eqref{eq:inv} by Lemma~\ref{lem:pub}. At a query on bit $i$,
restrict the current safe witness to $\dom a\cup V(P)$. This uses at
most $2r$ coordinates. Extend it safely to include $i$ by
Lemma~\ref{lem:safe}, using at most $2r+1\le d$ coordinates. Take the
child indexed by the projected value at $i$. The extension sees the
child path. Any witness seeing that path sees the parent path, so the
child still respects the exclusions. This argument also handles a
query on a previously fixed bit.

The finite branch must reach a stop. Its safe witness sees both the
path and the empty conjunction in $\Gamma$, contradicting~\eqref{eq:inv}.
This rules out the assumed small cost.
\end{proof}

\clearpage
\section{The coupled-flow separation}\label{sec:application}

The construction of~\cite{Flow} has a switch count $T$ between
$0$ and $2k$ and two flow layers imposing
\[
                  T\equiv k+1\pmod 2,\qquad T\equiv k\pmod{k+1}.
\]
The second condition forces $T=k$, which the first forbids. In a
local probe a defect in one layer can be kept away from the probed
vertices. The choice of layer depends on the characteristic. The
integer totals, by contrast, are available to semantic rounding after
one round. The binary encoding and regularization preserve the local
interpretation~\cite[Sections~3--6]{Flow}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the family of~\cite[Theorem~1.1]{Flow} at width $d=4r$ for each
integer $r\ge1$. The precise count from the Lean construction
\cite{FrontierFlow} is
\[
 N=39\left(6{,}000{,}000\,d
    \bigl(\lfloor\log_2(2(48d+1))\rfloor+2\bigr)+96d\right).
\]
The instance is unsatisfiable, survives at width $d$, and has empty
second semantic closure. We have $r\le N$ and $2(48d+1)\le N$.
Substitution of $d=4r$ gives
\[
 N\le 10^9 r(\lfloor\log_2 N\rfloor+2).
\]
Apply Theorem~\ref{thm:transfer} and substitute this lower bound on $r$
in $r^2/(2N)$. Proposition~\ref{prop:complete} supplies the existence of
a refutation. As $r$ is unbounded, so are the resulting lengths.
\end{proof}

\section{Comparison with synchronized width}\label{sec:li}

Here is a second derivation of the asymptotic conclusion for the
original flat and hybrid models of Li. Fix a nonempty finite set
$\mathcal S$ of finite fields. On the Boolean cube, Li's level-$d$
test maintains a subspace of multilinear degree at most $d$ for each
field. It starts with indicators of forbidden tuples, closes under
linear combinations and multiplication by literal indicators when
the resulting function has degree at most $d$, and transfers tuple
indicators on at most $d$ bits between fields. Its least detecting
level $\lambda_{\mathcal S}$ is the first at which one of the spaces
contains $1$~\cite[Definition~3.1]{Li}.

\begin{proposition}\label{prop:width}
If $d\ge3$ and $H$ survives at width $d$, then its exact-one CNF
satisfies $\lambda_{\mathcal S}>d$.
\end{proposition}
\begin{proof}
Follow a finite derivation at level $d$, keeping a cumulative list of
shared exclusions. A finite derivation suffices because the closure
rules have finitely many premises per application. In each field
maintain a formal derivation of every acquired function in its
multilinear representation. The initial false-clause indicators vanish
under the corresponding row. For binary conflicts use the scope of
all three bits of that row. The same multiplication calculation as
in Lemma~\ref{lem:pub} uses temporary degree at most $d+1\le 2d$.

When a field sends the indicator $e_u$ of a pattern $u$, replay its
derivation under the extra pins $u$. All prior inputs are still valid.
Since $e_u-1$ is now an admissible input on $\dom u$, subtraction
rejects $u$. Add $u$ to the exclusions, making $e_u$ available as
a zero line over every field. This simulates the transfer without
sending a field equation. A derivation of $1$ would reject the empty
probe, in contradiction with survival.
\end{proof}

With $N$ original bits and input width three, Li's
Theorem~1.1 gives $\log(2+s)\ge c_{\mathcal S}\lambda_{\mathcal S}^2/N$
for the minimum cost $s$ in either model. Proposition~\ref{prop:width}
and $d=\Omega(N/\log N)$ give the same asymptotic separation.
This route allows constants depending on $\mathcal S$. The direct
argument gives one explicit constant for all choices of fields.

\section{Formal verification and scope}\label{sec:lean}

The Lean development~\cite{Exchange} uses CSLib Frontier, CSLib~\cite{CSLib}
and Mathlib~\cite{Mathlib}. The ancillary material includes a copy of
the new source file, statement checks and a verification script. The
pinned revision uses Lean 4.38.0-rc2. In the namespace
\texttt{Cslib.Logic.PL.CoupledFlow}, the following declarations give the
main correspondence.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Definition~\ref{def:exchange} and tree rules & \texttt{ExchangeInput}, \texttt{Exchange}\\
Proposition~\ref{prop:complete} & \texttt{exchange\_iff\_no\_cover}\\
Theorem~\ref{thm:transfer} & \texttt{Survives.exchange\_size}\\
Theorem~\ref{thm:main} & \texttt{coupled\_flow\_exchange}\\
\bottomrule
\end{tabular}
\end{center}

The proof uses \texttt{PC.IsProof} on formal twins. The projected
calculation on functions has budget $r+1$. The library's lift from
Boolean-cube derivability to formal PC uses one further degree, so
the Lean proof needs $r+2\le 2d$. It uses the original
\texttt{Survives} predicate, including its extra moment tests, and
only its PC rule is needed for the argument. Each of the three named
results depends only on propositional extensionality, classical choice
and quotient soundness. The comparison with Li's syntax and the
second derivation in Section~\ref{sec:li} are on paper.

\paragraph{What is charged.}
A short publication may require a long certificate. The theorem bounds
the sum of all certificate monomials and the query and publication
charges. It need not force many publications. For instance, any single
native refutation can serve as one final certificate. Conversely,
charging the length of a clause is unnecessary here because the proof
needs just one conjunction for its falsifying assignment.

The bound leaves open the effect of exchanging arbitrary polynomial
identities or inequalities. It gives no running-time lower bound for
unrestricted algorithms. Even within the present model the exponent
loses two powers of $\log N$. One question is whether survival can
be achieved at width proportional to $N$ while keeping the two-round
semantic upper bound. Theorem~\ref{thm:transfer} would then give
$\exp(\Omega(N))$ cost. The decision tree in
Proposition~\ref{prop:complete} uses $2^N-1$ queries and $2^N$
constant-cost leaf certificates, so this would be sharp up to a
constant in the exponent.

\paragraph{Acknowledgments and disclosure.}
The argument builds on Yangcheng Li's simultaneous pruning lemma and
on the polynomial calculus and exact-cover libraries of the CSLib
Frontier contributors. OpenAI Codex was used extensively to develop
the proof, implement and check the Lean formalization, compare primary
sources, and draft and revise the manuscript. Separate AI agent
contexts reviewed the argument and code. These checks do not constitute
human peer review.

\end{document}